\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathpazo,microtype,booktabs,xcolor,fancyhdr}
\usepackage[scaled=.92]{helvet}

\usepackage{hyperref}
\definecolor{ink}{HTML}{163747}
\definecolor{link}{HTML}{155A65}
\newcommand{\ArticleTitle}{Terminal discrepancy in behind-first allocation}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={\ArticleTitle},pdfkeywords={fair division, load balancing, equal cardinality partition, convex functions}}
\ifdefined\Anonymous
 \hypersetup{pdfauthor={}}
\else
\newcommand*{\AuthorName}{Mingon Kim}
\newcommand*{\Affiliation}{Independent Researcher, Busan, Republic of Korea}
\newcommand*{\ResearchID}{0009-0004-3573-9929}
\newcommand*{\Email}{}
\newcommand*{\FundingText}{This research received no external funding.}
\newcommand*{\InterestText}{The author declares no competing interests.}
 \hypersetup{pdfauthor={\AuthorName}}
\fi
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\dr}{\Delta}
\newcommand{\opt}{D^*_{n,R}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1}}
\newcommand{\urlref}[2]{\href{#1}{#2}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}\ArticleTitle\par}
\medskip
\ifdefined\Anonymous
  \vspace{8mm}
\else
  {\large\AuthorName\par}
  \smallskip
  {\small\Affiliation\par}
  \ifx\ResearchID\empty\else {\small ORCID \href{https://orcid.org/\ResearchID}{\ResearchID}\par}\fi
  \ifx\Email\empty\else {\small\href{mailto:\Email}{\Email}\par}\fi
\fi
\end{center}
\begin{abstract}
In each round of behind-first allocation, players with smaller cumulative
totals receive larger items. We compare the final range of totals with the
spread of the last round. For two players and the profile $(1-x)^p$ with
positive integer $p$, the ratio has period $2^p$ in the number of rounds.
A backward pairing argument yields an exact formula for its maximum and
shows that the sharp eventual factor has order $(p/\log 2)^p/p$.
For any fixed number of players the sharp universal factor is one when
the profile is continuous, nonincreasing and has a continuous negative
derivative near the endpoint. For strictly decreasing convex profiles,
doubling of the endpoint increment characterizes boundedness of the
iterated contraction estimate relative to the last spread. For one smooth strictly convex profile flat to every order, the ratio
diverges on all sufficiently fine grids even for optimal equal-cardinality
partitions. We give an additive replacement for an earlier product bound.
\end{abstract}
\noindent{\small\textbf{Keywords.} Fair division, greedy allocation, load balancing, convexity, discrepancy.\\
\textbf{Mathematics Subject Classification (2020).} 90B35, 90C27, 26A51.}

\section{Introduction}\label{sec:intro}
Suppose the most valuable items go first, and in each round the player
who has received the least gets first choice. Even when the scores end
close together, their difference may dwarf the values still at stake
in the last round. Which feature of the list determines this discrepancy?
And could a planner who knows the entire list do better by ignoring
the order of play?

Consider a common list of $M=nR$ items with values
$v_0\ge\cdots\ge v_{M-1}>0$. In round $r=0,\ldots,R-1$, each of $n\ge2$
players receives one of the items $nr,\ldots,nr+n-1$. The \emph{behind-first}
rule orders the players by increasing total before the round and gives them
these items in the displayed order. Ties have no effect on the multiset of
new totals, so the final range is well defined. Write $G_i(r)$ for the
total of player $i$ after $r$ rounds, with $G_i(0)=0$, and put
\begin{align*}
 D_r&=\max_iG_i(r)-\min_iG_i(r), &
 \delta_r&=v_{nr}-v_{nr+n-1},\\
 \gamma_r&=\min_{0\le i<n-1}(v_{nr+i}-v_{nr+i+1}), &
 \dr&=\delta_{R-1}.
\end{align*}
We also consider $\opt$, the smallest final range over \emph{all}
partitions of the items into $n$ sets of size $R$. These partitions may ignore the rounds. Thus $\opt\le D_R$. Both ranges and all the gaps
are invariant under addition of a constant to every item.
Whenever we divide by $\dr$ we have $\dr>0$.

For a fixed continuous nonincreasing profile $f$ on $[0,1]$, positive on
$[0,1)$, let $v_k=f(k/M)$. We ask when
\begin{equation}\label{eq:law}
                  D_R\le C\dr\qquad\text{for all sufficiently large }R.
\end{equation}
Unless stated otherwise, $n$ and $f$ are fixed before $R$ tends to infinity.
Even when $C$ is universal, the threshold may depend on both. The distinction
between absolute and relative error is essential. The final range always
tends to zero for a continuous profile, yet it may be exponentially larger
than $\dr$.

\subsection{Prior work}
The LD or restricted LPT rule of scheduling \cite[v13, Section 2]{B}
also appears in the algorithm of Vil\`a and
Pereira \cite[Section 3, Algorithm 1]{VP} for the minimax bin-packing
problem studied by Brusco, K\"ohn and Steinley \cite{BKS}. Take the specified sets
of items to be the consecutive rounds. Their opposite ordering gives
behind-first and bounds the range by $\max_r\delta_r$. The minimax objective
in that problem is the largest bin total. Here we study differences of
totals at the possibly much smaller scale of the last block.

Diaz \cite[Section III.D, p.~12]{D} proposed \eqref{eq:law} in Conjecture~18
for a class including smooth profiles and certain singular starts. Lemma~11
there gives the maximum-spread bound. Proposition~12 gives a two-player
criterion, and Theorem~14 treats convex profiles under a gap condition,
including $C^2$ convex profiles with strictly negative derivative everywhere.
Arslan's one-round contraction \cite[Lemma A]{A} leads to the upper bound
$U$ below \cite[v13, (5)]{B}. Theorem~9 of the latter paper gives a refinement.
Jung \cite[Theorems 1 and 2]{J} used a variance bound and conditions on the
spreads after entry into a controlled range.

The conjecture fails in general. There are convex $C^1$ counterexamples
for each $n$ \cite{M} and a single convex $C^1$ example for all $n$
\cite[v13, Theorem 14]{B}. Jung \cite[Theorem 4(b)]{J} gives a smooth
staircase without convexity. Section~7 of \cite{J} asks about smooth strict
convexity at a flat endpoint, optimal constants for powers and the sharp
constant when $f'(1)<0$. We answer the first question in the existence
sense. The specific exponential remains open (Section~\ref{sec:near}).

\subsection{Results}
The common upper bound used below is
\begin{equation}\label{eq:defU}
 U_{n,R}=\max_{0\le r<R}\left(\delta_r-\sum_{s=r+1}^{R-1}\gamma_s\right).
\end{equation}
Each term measures what can remain of one round's spread after subsequent
minimum gaps have been deducted. We write $U=U_{n,R}$ when the grid is clear.
\begin{itemize}
\item Theorem~\ref{thm:one} gives $D_R\le U=\dr$ eventually at a regular
endpoint. Proposition~\ref{prop:many} gives explicit conditions allowing
$n$ to grow. Theorem~\ref{thm:power} treats power-law derivatives
without a curvature assumption.
\item For two players and integer powers, Theorems~\ref{thm:period}
and~\ref{thm:optimal} determine the sharp eventual factor by looking at
a single short game. The key is that a block can be paired recursively
without changing its final zero discrepancy.
\item For strictly decreasing convex profiles, Theorem~\ref{thm:double}
characterizes boundedness of $U/\dr$ by the behavior of just the last two
rounds over all grids. This equivalence concerns $U$. Cancellation can make
the actual range smaller.
\item In Theorem~\ref{thm:main} a single smooth strictly convex profile gives
$\log(\opt/\dr)\sim 2R^3$ for every fixed $n$. Sections~\ref{sec:flat}
and~\ref{sec:near} examine the robustness of this obstruction and the
different role of the assignment rule at a slower exponential scale.
\item Section~\ref{sec:product} revisits a superseded product bound \cite{A,B}.
Section~\ref{sec:arith} constructs a single convex profile with a uniformly
bounded number of exceptional transitions and unbounded relative error,
answering a question in the addendum to \cite{M}.
\end{itemize}

\section{Sharp bounds at a regular endpoint}\label{sec:upper}
\begin{lem}[Arslan's contraction and its iteration]\label{lem:contract}
For behind-first,
\begin{align}
 D_{r+1}&\le\max\{\delta_r,D_r-\gamma_r\},\label{eq:pair}\\
 \opt&\le D_R\le U\le\max_{0\le r<R}\delta_r,\qquad U\ge\dr .
 \label{eq:suffix}
\end{align}
\end{lem}
\begin{proof}
For \eqref{eq:pair}, which is Lemma A of \cite{A}, consider two players with
old totals $a\le b$ receiving $x\ge y$. Their new directed differences are
$(x-y)-(b-a)\le\delta_r$ and $(b-a)-(x-y)\le D_r-\gamma_r$. Take the
maximum over pairs. A term $\delta_r$ introduced at round $r$ loses $\gamma_s$ at each
later step $s$ when iterating the maximum. More precisely, induction gives
\[
 D_k\le\max\left\{-\sum_{s<k}\gamma_s,\
             \max_{0\le r<k}\left(\delta_r-\sum_{r<s<k}\gamma_s\right)\right\}
 \qquad(1\le k\le R).
\]
At $k=R$ the first term is nonpositive and the second is at least $\dr$.
This proves \eqref{eq:suffix}.
\end{proof}

Arslan \cite[v13, Proposition 13]{B} obtains the factor one for $C^1$
profiles with $f'<0$ on $[0,1]$. We require this only near $1$.
\begin{thm}\label{thm:one}
Let $f$ be continuous and nonincreasing on $[0,1]$, positive on $[0,1)$
and $C^1$ near $1$, with $f'(1)<0$. Then for every fixed $n\ge2$,
\[
                D_R\le U=\dr\quad\text{for all sufficiently large }R .
\]
The constant $1$ is sharp for each $n$, answering Question 3 of \cite{J}.
\end{thm}
\begin{proof}
Choose $a<1$ and $m>0$ such that $-f'\ge m$ on $[a,1]$ and the oscillation
of $f'$ there is at most $m/(n-1)$. This is possible by continuity at $1$.
Call a round late if $nr/M\ge a$. For late rounds $\gamma_r\ge m/M$.
By integrating $-f'$ over two intervals of the same length $(n-1)/M$, for
successive late rounds we get
\[
           |\delta_r-\delta_{r+1}|\le m/M\le\gamma_{r+1}.
\]
Summation gives $\delta_r\le\dr+\sum_{s>r}\gamma_s$ throughout this tail.
For every earlier round the sum includes all late rounds. Their minimum gaps
sum to at least $m(R-\lceil aR\rceil)/M\to m(1-a)/n>0$. Meanwhile
$\max_r\delta_r\to0$ by uniform continuity. Thus \eqref{eq:suffix} gives the result.

For $f(x)=2-x$, all gains agree after each pair of rounds. After the first
round of a pair the totals are equally spaced, so their order reverses and
the next round equalizes them. Every odd $R$ gives $D_R=\dr>0$.
\end{proof}

\key{Quantifiers.}
The sharp constant is independent of $n$. The threshold need not be uniform
over profiles. In fact no finite factor works at a common threshold over the
class. At a fixed $R\ge2$ take $f(x)=1+e^{-Lx}$. The first item contributes
one unit above the baseline and the sum of all other excesses tends to zero
as $L\to\infty$, while $\dr\to0$. Each of these profiles has $f'(1)<0$.

\begin{prop}\label{prop:many}
Suppose $f$ is nonincreasing and $L$-Lipschitz on $[0,1]$, with $-f'\ge m>0$
and $f'$ $H$-Lipschitz on $[a,1]$, $0\le a<1$. Then $D_R\le U=\dr$ whenever
\[
 R(1-a)\ge2,\qquad
 \frac{Hn(n-1)}{M}\le m,\qquad
 \frac{Ln(n-1)}{M}\le\frac{m(1-a)}{2}.
\]
In particular this applies eventually when $n=o(\sqrt M)$.
\end{prop}
\begin{proof}
On the late rounds defined above, the two intervals of integration are
translates by $n/M$. The change of spread is at most $Hn(n-1)/M^2\le m/M$.
For earlier rounds the spread is at most $L(n-1)/M$, whereas the sum of
minimum gaps on late rounds is at least $m(1-a)/(2n)$. The same telescoping
argument applies.
\end{proof}

\subsection{Singular starts and powers}\label{sec:powers}
For two examples following Conjecture~18 in \cite{D},
\cite[v1, Section 3]{A} treats the initial phase. Arslan
\cite[v13, Theorem 11 and Corollary 12]{B} obtains bounded factors under
global gap or power conditions. Here the factor is one for both examples,
and Theorem~\ref{thm:power} uses only a local derivative estimate.
\begin{cor}\label{cor:sing}
For $f(x)=e^{-5\sqrt{x}}$ and for $v_k=H_M-H_k$, with
$H_k=\sum_{i=1}^k 1/i$ and $H_0=0$, one has $D_R\le\dr$ for each fixed
$n$ and all sufficiently large $M=nR$.
\end{cor}
\begin{proof}
The first profile satisfies Theorem~\ref{thm:one}. For the second,
\[
 \delta_r=\sum_{i=1}^{n-1}\frac{1}{nr+i},\quad
 \gamma_r=\frac{1}{nr+n-1},\quad
 \delta_r-\delta_{r+1}\le\frac{n(n-1)}{(nr+1)^2}.
\]
In particular $\delta_r-\delta_{r+1}\le\gamma_{r+1}$ once $r\ge r_0(n)$.
Telescope from there. For the finitely many earlier rounds the spreads are
fixed while the sum of later minimum gaps diverges. Apply \eqref{eq:suffix}.
\end{proof}

\begin{thm}\label{thm:power}
Let $f$ be continuous, nonincreasing on $[0,1]$, positive on $[0,1)$ and
differentiable on an interval $(a,1)$. Suppose that for some $p>0$ and
$0<c\le C$,
\[
               c t^{p-1}\le -f'(1-t)\le C t^{p-1}\qquad(0<t<1-a).
\]
For each fixed $n$, $D_R=O(M^{-p})$ and $\dr\asymp M^{-p}$. In particular
\eqref{eq:law} holds without an auxiliary hypothesis on earlier rounds.
\end{thm}
\begin{proof}
Choose $a<b<1$ and restrict first to rounds with $nr/M\ge b$. Write
$j=R-r$, counting from the end starting at one. The distances of every point
in the round's sampling interval from $1$ lie between $j/M$ and $nj/M$,
since $n(j-1)+1\ge j$. By the mean value theorem there exist $A,B>0$ depending on $c,C,n,p$ such that
\[
 A M^{-p} j^{p-1}\le\gamma_r\le\delta_r\le B M^{-p} j^{p-1}.
\]
In particular this bounds the last spread on both sides. For $j\ge2$, summing
over $\lceil j/2\rceil\le k<j$ gives
$\sum_{s>r}\gamma_s\ge A' M^{-p} j^p$ for some $A'>0$. Indeed there are
$\lfloor j/2\rfloor$ terms and $k^{p-1}\ge \min(1,2^{1-p})j^{p-1}$
throughout this range, also for $0<p<1$. Thus only a bounded
number of final rounds can contribute a positive term to \eqref{eq:suffix}
among these late rounds. For earlier rounds the same sum over the late
segment is bounded below by a positive constant, since its length is
asymptotic to $(1-b)R$ and the sum over the upper half of those reverse
indices is $\gg M^{-p}R^p$. Uniform continuity makes every spread $o(1)$.
This proves the upper bound.
\end{proof}

\key{Scope.} This includes every fixed power $(1-x)^p$ and profiles with
comparable endpoint derivatives even if curvature changes sign. The bound
may depend on $p$. The next section determines this dependence for
two players and pure integer powers.

\begin{cor}\label{cor:taylor}
If a smooth nonincreasing profile violates \eqref{eq:law} for every finite
$C$, then all its derivatives of positive order vanish at $1$.
\end{cor}
\begin{proof}
If $p\ge1$ is the first order with $f^{(p)}(1)\ne0$, Taylor expansion gives
$-f'(1-t)\sim c t^{p-1}$ with $c>0$. Apply Theorem~\ref{thm:power}.
\end{proof}

\section{Exact constants for two players and integer powers}\label{sec:exact}
Let $n=2$ and $f(x)=(1-x)^p$ for a positive integer $p$. Multiplying the
values by $(2R)^p$ leaves the ratio unchanged. In these units write
\[
 d_j=(2j)^p-(2j-1)^p,\qquad
 Z_p(R)=(2R)^p D_R\quad(R\ge1),\qquad Z_p(0)=0 .
\]
The two-player rule replaces a range $x$ by $|x-d_j|$ for
$j=R,R-1,\ldots,1$, in that order. The order matters. The first round
has spread $d_R$ and the last one has spread $d_1=2^p-1$.

Classical Prouhet--Thue--Morse cancellation provides a prescribed sign
pattern annihilating polynomials up to a given degree. Richman
\cite[Sections 4 and 6]{R} relates these signs to iterated differences.
In the greedy duel of Cooper and Dutle \cite{CD} the order converges to
the Thue--Morse sequence as the hit probability tends to zero. Bettin,
Molteni and Sanna \cite{BMS} obtain signed Thue--Morse blocks in greedy
harmonic approximations.
Here the issue is whether the \emph{adaptive} absolute differences actually
produce the cancellation on a complete finite block. The following
backward argument ensures this at every starting index.

\begin{lem}[Pairing consecutive steps]\label{lem:pairing}
Let $a_0\ge\cdots\ge a_{2m-1}\ge0$ and set $b_i=a_{2i}-a_{2i+1}$.
If successive absolute differences against $b_0,\ldots,b_{m-1}$, starting
at zero, finish at zero, then so do successive absolute differences
against $a_0,\ldots,a_{2m-1}$.
\end{lem}
\begin{proof}
Write $y_i$ for the range before compressed step $i$. Since $y_m=0$ and
$y_i\le b_i+y_{i+1}$,
\[
          y_i\le\sum_{k=i}^{m-1} b_k\le a_{2i},
\]
since the middle sum equals
$a_{2i}-a_{2m-1}-\sum_{k=i}^{m-2}(a_{2k+1}-a_{2k+2})$. Starting at $y_i$,
the two original steps therefore give
$\big|\,|y_i-a_{2i}|-a_{2i+1}\big|=|y_i-b_i|=y_{i+1}$.
Induction from $y_0=0$ proves the claim.
\end{proof}

\begin{thm}[Exact periodicity]\label{thm:period}
For every positive integer $p$ and every $R\ge0$,
\[
                       Z_p(R+2^p)=Z_p(R).
\]
\end{thm}
\begin{proof}
Take any consecutive block of $2^p$ weights $d_j$ in descending index
order. With $X$ equal to twice the first index, its entries are
$P(X-2i)-P(X-2i-1)$, where $P(x)=x^p$. Write
$\nabla_h P(x)=P(x)-P(x-h)$. After $q$ pairings the list is
\[
  \left[\left(\prod_{\ell=0}^{q}\nabla_{2^\ell}\right)P\right]
       (X-2^{q+1}i),\qquad 0\le i<2^{p-q},
\]
where the product denotes composition.
For $q=0$ the expression means $\nabla_1 P(X-2i)$.
For $q<p$ each list is nonnegative and nonincreasing. Indeed each
difference of order $q+1$ is an iterated integral of $P^{(q+1)}$ over a
box of the indicated side lengths. The smallest possible argument is
$X-2^{q+1}(2^{p-q}-1)-(2^{q+1}-1)=X-2^{p+1}+1\ge1$,
since the first index is at least $2^p$. That derivative is nonnegative and nondecreasing. At $q=p$ the sole
entry is zero because the difference has order $p+1$. Applying
Lemma~\ref{lem:pairing} successively in reverse proves that the original
block takes zero to zero. In a game of $R+2^p$ rounds the remaining
weights are precisely the weights of the $R$-round game.
\end{proof}

For instance, for $p=2$ and $R=4$ the weights are $15,11,7,3$.
The compressed list is $4,4$, and the original ranges after each step are
$15,4,3,0$. The same return to zero occurs if all four weights are
increased by a common multiple of four.

\begingroup
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{1pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\begin{thm}[Optimal eventual factor]\label{thm:optimal}
Let $K_p$ be the least constant in \eqref{eq:law} for these profiles and
two players. Put
\[
       j_p=\min\{j\ge1:d_{j+1}\le2d_j\},\qquad
       S_j=d_j-\sum_{i=1}^{j-1}d_i .
\]
Then
\begin{equation}\label{eq:optimal}
  K_p=\max_{j\ge1}\frac{S_j}{2^p-1}
     =\frac{S_{j_p}}{2^p-1},\qquad
  K_p\asymp\frac1p\left(\frac{p}{\log 2}\right)^p
       \quad (p\to\infty).
\end{equation}
The factor is attained at every $R=j_p+k2^p$ for integers $k\ge0$.
\end{thm}
\begin{proof}
For two players $\gamma_r=\delta_r$. Consequently \eqref{eq:suffix}
gives $Z_p(R)\le\max_{1\le j\le R} S_j$. Conversely, in the game of $j$
rounds the first spread is $d_j$, and all subsequent rounds together can
reduce it by at most $\sum_{i<j}d_i$. Thus $Z_p(j)\ge S_j$. By
Theorem~\ref{thm:period} every such lower bound recurs at arbitrarily
large lengths. This explains why small games determine an eventual factor.

For $p=1$ we have $K_1=1$. Suppose $p>1$ and write $r_j=d_{j+1}/d_j$.
Since $d_j=\int_{2j-1}^{2j}p u^{p-1}\dd u$, the ratio $r_j$ is a weighted
average of the strictly decreasing function $(1+2/u)^{p-1}$ on this interval.
In particular $r_j$ strictly decreases to one and
\begin{equation}\label{eq:rj}
 \left(1+\frac1j\right)^{p-1}\le r_j
       \le\left(1+\frac1{j-1/2}\right)^{p-1}.
\end{equation}
Now $S_{j+1}-S_j=d_{j+1}-2d_j$, giving the precise maximum.

For the order of growth write $a=\log 2$, $z=(2^{1/(p-1)}-1)^{-1}$ and
$J=j_p$. By \eqref{eq:rj}, $z\le J\le\lceil z+1/2\rceil$, so
$J=p/a+O(1)$. In particular
\begin{equation}\label{eq:dJ}
       d_J=(2J)^p\big(1-(1-1/(2J))^p\big)\asymp(2p/a)^p .
\end{equation}
Indeed $(1-1/(2J))^p\to e^{-a/2}$ and $p\log(Ja/p)=O(1)$.
The same comparison holds within any fixed distance of $J$.
Use the identity
\[
 S_J=d_1+\sum_{j=1}^{J-1}d_{j+1}(1-2/r_j).
\]
All summands are nonnegative. For $j<J$ one has
$d_{j+1}\le 2^{-(J-j-1)}d_J$. Moreover
\[
           0\le 1-2/r_j\le C(J-j+1)/p
\]
with an absolute $C$ for large $p$. For $j<J/2$ this follows by increasing
$C$. For $J/2\le j<J$, use $1-2/r_j\le\log(r_j/2)$ and the upper bound
in \eqref{eq:rj}. The function $L(x)=(p-1)\log(1+1/x)$ satisfies
$L(z)=a$ and $|L'(x)|=(p-1)/(x(x+1))\asymp 1/p$ throughout
$[J/2-1,J+1]$ for large $p$. Apply the mean value theorem between
$j-1/2$ and $z$. The sum of $(k+1)2^{1-k}$ over $k=J-j\ge1$ is finite, so
$S_J=O(d_J/p)$, including
$d_1\le 2^{1-J}d_J$.

For the reverse bound take $j=\lfloor z\rfloor-1$. Then
$1\le z-j<2$, so \eqref{eq:rj} gives
$\log(r_j/2)\ge L(j)-L(z)\ge c/p$ for some absolute $c>0$.
Hence $1-2/r_j\ge 1-e^{-c/p}\gg1/p$.
This one summand is $\gg d_J/p$ by \eqref{eq:dJ}. Dividing by $2^p-1$
proves \eqref{eq:optimal}.
\end{proof}

\begin{center}
\begin{tabular}{crrrrrrr}
\toprule
$p$ & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
$j_p$ &1&2&3&5&6&7&9\\
$K_p$ &1&$4/3$&$47/7$&$883/15$&$25406/31$&$93421/7$&$38588879/127$\\
\bottomrule
\end{tabular}
\end{center}
The table agrees with the finite search for $2\le p\le7$ in
\cite[Theorem 3 and Table 1]{J}. Optimality and recurrence answer Question 2 of
\cite[Section 7]{J} already for two players and positive integer exponents.
Pairing here uses the two-player recurrence.
\endgroup

\section{A two-round test for convex profiles}\label{sec:doubling}
For this section $f$ is continuous, strictly decreasing and convex.
Measure distance from the endpoint by $t$ and write
\[
 F(t)=f(1-t)-f(1),\qquad
 \dr=F(1/R)-F(1/(nR)).
\]
Convexity with $F(0)=0$ gives $F(u)\le (u/v) F(v)$ for $0\le u\le v$,
$v>0$. In particular
\begin{equation}\label{eq:scale}
         (1-1/n)F(1/R)\le\dr\le F(1/R).
\end{equation}

\begin{thm}\label{thm:double}
For each fixed $n\ge2$ the following conditions are equivalent.
\begin{enumerate}
\item[(i)] There exist $K<\infty$ and $0<\eta\le1/2$ such that
$F(2t)\le K F(t)$ for $0<t\le\eta$.
\item[(ii)] $\sup_{R\ge2}\delta_{R-2}/\dr<\infty$.
\item[(iii)] $\sup_{R\ge2}U_{n,R}/\dr<\infty$.
\end{enumerate}
Thus any one of the conditions for one fixed $n$ implies \eqref{eq:law} for
every fixed number of players, with constants allowed to depend on $n$.
\end{thm}
\begin{proof}
Condition (iii) gives (ii) since the penultimate term of \eqref{eq:defU}
yields $\delta_{R-2}\le U+\gamma_{R-1}\le U+\dr/(n-1)$.

For (ii) to (i), convexity gives
\[
 \delta_{R-2}=F(2/R)-F((n+1)/(nR))\ge \frac{n-1}{2n}F(2/R).
\]
Together with \eqref{eq:scale}, this gives $F(2/R)\le C F(1/R)$ for all
$R\ge2$. For $0<t\le1/3$ set $R=\lceil 1/t\rceil$. Since
$1/R\le t<1/(R-1)$ and $1/(R-1)\le2/R$,
\[
 F(2t)\le F(2/(R-1))\le C F(1/(R-1))
       \le C F(2/R)\le C^2 F(t).
\]

Assume (i). Write $h=1/(nR)$, $j=R-r$ and $y=j/R$. Round $r$ samples
the interval $[y-(n-1)h,y]$ in the $t$ coordinate. For $y\le\eta$ the
ordering of secant slopes of a convex function gives
\begin{equation}\label{eq:secant}
 \delta_r\le(n-1)h\,\frac{F(2y)-F(y)}{y}
          \le (n-1)h K\,\frac{F(y)}{y}.
\end{equation}
When $j\ge8$, there are at least $j/4$ later rounds with reverse indices
$\lceil j/2\rceil+1\le k\le j-1$. Their intervals lie to the right of
$y/2$ in the $t$ coordinate. Each of their adjacent gaps is at least
\[
             h\,\frac{F(y/2)}{y/2}\ge\frac{2hF(y)}{Ky}.
\]
Hence for $j\ge J=8+\lceil 2(n-1)K^2\rceil$ these later minimum gaps
already sum to at least \eqref{eq:secant}. For $j<J$ choose $R$ large enough that $2^{\lceil\log_2 J\rceil}/R\le\eta$.
Monotonicity and repeated doubling give
\[
 \delta_r\le F(J/R)\le K^{\lceil\log_2 J\rceil}F(1/R)
                    \le K^{\lceil\log_2 J\rceil}\frac{n}{n-1}\dr.
\]
For $y>\eta$, use all later rounds whose sampling intervals are contained
in $[\eta/2,3\eta/4]$. There are $\eta R/4+O(1)$ such rounds and each has
minimum gap at least $2hF(\eta/2)/\eta$. Their sum stays bounded away from
zero, whereas $\max_r\delta_r=o(1)$. This proves (iii) for large $R$, and
each remaining grid has $\dr>0$.
\end{proof}

\begin{cor}\label{cor:flat}
For smooth strictly decreasing convex profiles, $U/\dr$ is bounded if and
only if the first nonconstant Taylor term at $1$ has finite order.
\end{cor}
\begin{proof}
Finite order gives doubling. Conversely, doubling gives
$F(2^{-k}\eta)\ge K^{-k}F(\eta)$. This contradicts $F(t)=o(t^p)$ for an
integer $p>\log_2 K$.
\end{proof}
The conclusion concerns the loss in the iterated upper bound. The next
section gives examples in which even the optimal partition cannot keep up
with the decay of the terminal spread.

\section{Flat endpoints and unrestricted partitions}\label{sec:flat}
Compare the player holding item zero with any other player. After cancelling
a common baseline from the two sets of $R$ items, the difference takes the
form $\sum_{k=0}^{M-1}\sigma_k(v_k-f(1))$, where
\begin{equation}\label{eq:signs}
            \sigma_0=1,\qquad \sigma_k\in\{-1,0,1\}\quad(1\le k<M).
\end{equation}
Bounding all $3^{M-1}$ such differences away from zero is sufficient. This
also covers sign patterns that no allocation realizes.
\begin{thm}\label{thm:main}
For almost every $\lambda\in[0,1]$ the fixed function
\[
 f_\lambda(x)=1+\exp\!\left(-\frac{2}{(1-x)^3}-\lambda x\right)
 \quad (0\le x<1),\qquad f_\lambda(1)=1
\]
is a counterexample simultaneously for all $n\ge2$. It is positive, strictly
decreasing, strictly convex, and $C^\infty$ on $[0,1]$ with all positive-order
derivatives zero at $1$. For each fixed $n$ and all large $M=nR$,
\begin{equation}\label{eq:expl}
 \frac{\opt}{\dr}\ \ge \exp\!\left(2(M/n)^3-2M(M-1)-3\right)\ \longrightarrow\ \infty .
\end{equation}
Moreover, $\log(\opt/\dr)\sim\log(D_R/\dr)\sim 2R^3$.
\end{thm}
\begin{proof}
Write $t=1-x$ and $H(x)=\exp(-2/t^3)$. For $g=H(x)e^{-\lambda x}$ one has
$g'/g=-6t^{-4}-\lambda$ and
\[
 g''/g=(6t^{-4}+\lambda)^2-24t^{-5}\ge t^{-8}(36-24t^3)>0.
\]
Each derivative is $g$ times a polynomial in $1/t$, so extension by zero of $g$
across $1$ is smooth. In particular the function meets the regular case of
equation (19) of \cite[Section III.C, p.~8]{D}, with singular part zero.

Compare the player holding pick zero with any other player. The common ones
cancel. With $z=e^{\lambda/M}$ the signed difference of their totals is
\[
 z^{-(M-1)}P_\sigma(z),\qquad
 P_\sigma(z)=\sum_{k=0}^{M-1}\sigma_k H(k/M)z^{M-1-k},
 \quad \sigma_0=1,\quad \sigma_k\in\{-1,0,1\}.
\]
Every such polynomial
has degree $M-1$ and leading coefficient $H(0)=e^{-2}$. For a fixed complex root
$w$, the set of $\lambda$ with $|e^{\lambda/M}-w|<e^{-2M}$ has length at most
$2Me^{-2M}$, since the derivative of $e^{\lambda/M}$ is at least $1/M$.
The union over all roots and patterns has measure at most
\[
                    2M(M-1)3^{M-1}e^{-2M}.
\]
The bound is summable since $\log 3<2$. By the first Borel--Cantelli lemma, almost every fixed
$\lambda$ avoids every such root neighborhood for all sufficiently large $M$.
Factoring the polynomial and using $z^{-(M-1)}\ge e^{-1}$ bounds the absolute
difference below by $e^{-3-2M(M-1)}$. This common lower bound
holds for every pair compared above, hence for the range in every
partition and its minimum. Since
$0<\dr\le H(1-n/M)=e^{-2(M/n)^3}$, division proves \eqref{eq:expl}.
The exceptional set was chosen without reference to $n$ or the allocation.
Finally, $\dr\sim e^{-2R^3-\lambda}$, since the second endpoint sample has
excess at most $e^{-2(nR)^3}$. Now $\opt\le D_R\le\max_r\delta_r\le1$ and
\eqref{eq:expl} give the two logarithmic equivalents.
\end{proof}

\key{A genuine singular part.}
For fixed $0<\beta<1$, replacing $H(x)$ by $H(x)(2-x^\beta)$
preserves \eqref{eq:expl} and both logarithmic equivalents for almost
every $\lambda$. Smoothness and flatness at $1$ persist, but the
derivative at $0$ is now singular. The two factors of $g(2-x^\beta)$ are positive, decreasing and
convex. The factors of two in the leading coefficient and terminal upper bound
cancel. Taking $w(k)=k^\beta$, $a_M=-e^{-2}M^{-\beta}$ in (19) leaves the regular
part $1+2g(x)-(g(x)-g(0))x^\beta$, which is $C^1$ since $g(x)-g(0)=O(x)$ and whose
second derivative is $O(1+x^{\beta-1})\in L^1(0,1)$.
The stated difference estimates for $w$ follow by integrating its derivatives
for $k\ge1$ and treating $k=0$ separately.

\subsection{Arbitrarily small analytic multipliers}
The cost $O(M^2)$ in the exponent of \eqref{eq:expl} comes from multiplying
distances to all roots. A single coefficient of a power series can give a
lower bound with cost $O(M)$. Here we use the coordinate $t=1-x$.

\begin{thm}\label{thm:random}
Let $H$ be a smooth strictly increasing convex function on $[0,1]$ with
$H(0)=0$. Given $c>\log 3$, there exist positive increasing convex real
analytic functions $W$ arbitrarily close to $1$ in $C^\infty[0,1]$ such that
the profile $f(x)=1+H(1-x)W(1-x)$ satisfies
\begin{equation}\label{eq:linear}
             \opt\ge H(1)e^{-cM}
\end{equation}
for all sufficiently large $M$ and every divisor $n\ge2$ of $M$.
If $t\log(1/H(t))\to\infty$ as $t\downarrow0$, then for each fixed $n$,
\[
  \log(\opt/\dr)\sim\log(D_R/\dr)\sim\log(1/H(1/R)).
\]
\end{thm}
\begin{proof}
Choose $0<\rho<1$ with $\log 3+2\log(1/\rho)<c$ and take independent
uniform variables $\theta_j$ on $[0,1]$. For a fixed $\eps>0$ set
\[
       W(t)=1+\eps\sum_{j\ge1}\rho^j\theta_j t^j.
\]
The radius of convergence exceeds $1$ and the coefficients are nonnegative.
Almost surely $W$ is strictly increasing and strictly convex. For each
derivative order the uniform norm of the corresponding derivative of $W-1$
is $O_\rho(\eps)$, with a constant allowed to depend on the order. The
product $HW$ is strictly increasing and convex by the derivative test.

Fix a pattern \eqref{eq:signs}. Put $t_k=1-k/M$ and condition on all
variables except $\theta_{2M}$. The sum $\sum_k \sigma_k H(t_k)W(t_k)$ is
affine in this variable, of slope at least
\[
 \eps\rho^{2M}H(1)\left(1-\sum_{k=1}^{M-1}(1-k/M)^{2M}\right)
 \ge\eps\rho^{2M}H(1)\left(1-\sum_{k=1}^{\infty}e^{-2k}\right)
 >\tfrac12\eps\rho^{2M}H(1).
\]
For one pattern the excluded interval has length at most
$4\eps^{-1}\rho^{-2M}e^{-cM}$, uniformly in the variables conditioned on.
Integrating and taking the union over the patterns gives a probability at most $4\eps^{-1}3^{M-1}\rho^{-2M}e^{-cM}$. Summability and
Borel--Cantelli prove \eqref{eq:linear} almost surely. Taking $\eps$
arbitrarily small gives the asserted approximation. Apply \eqref{eq:scale}
to $HW$ to get $\dr\asymp H(1/R)$. The loss $cM$ is of lower order than
$\log(1/H(1/R))$ under the last hypothesis, while $D_R$ is bounded.
\end{proof}

For example, $H(t)=\exp(-A/t^p)$, extended by zero, qualifies for every
$p>1$ and $Ap\ge p+1$. Indeed $H''$ has the sign of $Ap-(p+1)t^p$.
In this case the multipliers preserve flatness to every order and
the leading logarithm is $AR^p$.

\subsection{A category statement for flat profiles}
Let $\mathcal X$ consist of the strictly increasing, strictly convex
$H\in C^\infty[0,1]$ with $H^{(d)}(0)=0$ for every $d\ge0$. Give it the
topology of uniform convergence of each derivative. A residual set below
contains a countable intersection of open dense subsets of $\mathcal X$.

\begin{prop}\label{prop:generic}
For any prescribed sequence $A_R>0$, a residual set of $H\in\mathcal X$
has the following property for $f(x)=1+H(1-x)$. There is a sequence
$R_\ell\to\infty$ such that $\opt>A_R\dr$ at $R=R_\ell$ simultaneously
for all $2\le n\le\ell$.
\end{prop}
\begin{proof}
The cone of nondecreasing convex functions with the stated zero derivatives
is closed in the Fr\'echet space $C^\infty[0,1]$. Strict increase and
strict midpoint convexity on every pair of distinct rational points give
a countable intersection of relatively open sets. These conditions exclude
every constant interval and every affine interval, respectively. Hence $\mathcal X$ is a $G_\delta$ subset of a completely
metrizable space and is itself completely metrizable, hence Baire.

For $m\ge2$ take the union over $R\ge m$ of the conditions
$\opt>A_R\dr$ for $2\le n\le m$ simultaneously. This set is open since each
optimum is the minimum of finitely many continuous functions. To see
density, fix $H$ in any open neighborhood in $\mathcal X$. Take a smooth
nondecreasing cutoff $\chi$ equal to zero on $(-\infty,1]$ and to one on
$[2,\infty)$. Put
\[
          H_\eta(t)=\int_0^t\chi(s/\eta)H'(s)\dd s .
\]
This function is convex and nondecreasing. It converges to $H$ in
$C^\infty$ as $\eta\downarrow0$, since on $[0,2\eta]$ every derivative of
$H$ is $O(\eta^L)$ for each $L$, absorbing all powers from the cutoff.
On $[2\eta,1]$ the error is constant, of absolute value at most $H(2\eta)$.
Choose $\eta$ small with $H_\eta(1)>0$ and then $R\ge m$ with $1/R<\eta$.

For $H_\eta(t)e^{\lambda t}$ the last spread vanishes. Every signed sum
\eqref{eq:signs} is a polynomial in $e^{\lambda/(nR)}$ with leading coefficient
$H_\eta(1)>0$. An arbitrarily small $\lambda>0$ avoids the finitely many
zeros on these grids, so each optimum is strictly positive. Adding
$\eps H$ to this product for sufficiently small $\eps>0$ restores membership
in $\mathcal X$ while retaining all strict inequalities and staying in the
original neighborhood. Intersect the open dense sets over $m$. Choosing
$m$ larger than the previous $R_\ell$ at each step gives the subsequence.
\end{proof}

\section{A prescribed exponential endpoint}\label{sec:near}
The preceding analytic multiplier argument loses an exponential factor in $M$.
For the scale singled out in \cite[Section 7, Question 1]{J}, we use the fact that only
a short tail of assignments can respond to a late change of a single item.
\begin{thm}\label{thm:near}
Let $F(x)=1+\exp(-2/(1-x))$ for $x<1$, $F(1)=1$. There is a positive strictly
decreasing, strictly convex $f\in C^\infty[0,1]$ such that, for every $d\ge0$
and every $A>0$,
\[
 (f-F)^{(d)}(1-t)=o(e^{-A/t})\qquad(t\downarrow0).
\]
For this one $f$, behind-first satisfies $D_R/\dr\to\infty$ for every fixed $n$.
\end{thm}
\begin{proof}
Fix a smooth bump $0\le\psi\le1$ supported on $[-1,1]$, with $\psi(0)=1$.
For each sufficiently large integer $M$, put $u=M^{2/3}$. Choose an integer
$J_M\in[u,4u]$ coprime to $M$. Indeed Bertrand's postulate applied to
$\lfloor u\rfloor$ and twice that integer supplies two distinct primes in
$[u,4u]$, at most one of which can divide $M$ since $u^2>M$. Put
\[
 x_M=1-J_M/M,\qquad h_M=1/(3M^2),\qquad
 b_M(x)=e^{-u}\psi((x-x_M)/h_M).
\]
The fraction $x_M$ has reduced denominator $M$. Every sample point of every
smaller grid is at distance at least $1/(M(M-1))$ from it. Thus $b_M$ changes
only one sample on its own grid and none on any earlier grid.

We construct $f=F+\sum_{M\ge M_0}\theta_M b_M$, with $0\le\theta_M\le1$.
All derivative series converge uniformly, by the bounds $C_d M^{2d}e^{-M^{2/3}}$.
On the support of $b_M$, $\tfrac12 M^{-1/3}\le t=1-x\le5M^{-1/3}$, so multiplying those
bounds by $e^{A/t}$ still gives a summable sequence. Each individual bump
vanishes near $1$, proving the asserted little-oh estimate by dominated
convergence. On the supports $|F'|=2t^{-2}e^{-2/t}$ and
$F''=4(1-t)t^{-4}e^{-2/t}$ dominate the sum of the absolute perturbations to
the corresponding derivatives for $M_0$ sufficiently large. Indeed the derivative bounds weighted by $e^{3/t}$ have arbitrarily small
total when $M_0$ is large, and all supports then lie in $t<1/2$. This estimate
is uniform in the choices of the coefficients. Away from the supports the
strict monotonicity and strict convexity of $F$ persist.

Choose $\theta_M$ in increasing order of $M$.
At this stage all other samples on this grid are fixed, including the
effects of every earlier bump. For each divisor $2\le n\le M$
fix a deterministic tie convention. All rounds before the one containing pick $M-J_M$ use
unchanged samples. The order for its entire round is fixed at the start of
that round, so the recipients through this pick are independent of $\theta_M$. Compare that recipient with one specified other player.
Each possible subsequent assignment gives a final difference of the form
$a+\theta_M e^{-u}$. Each of the $J_M-1$ later items contributes with sign $+1$, $-1$ or
$0$ to this comparison. Enumerating all $3^{J_M-1}$ patterns per divisor
covers even those assignments that depend on $\theta_M$.
The length excluded by requiring all absolute differences to exceed $e^{-10u}$
is at most $2M3^{4u}e^{-9u}<1$ for large $M$. A choice thus exists and will be
preserved by all later bumps. Tied players merely permute the multiset of new
totals, so $D_R$ is tie-independent. At $t=n/M$ and $t=1/M$ the excess over $1$ is
$e^{-2/t}(1+o(1))$ by the perturbation estimate with $A=2$.
Thus $\dr\sim e^{-2M/n}$ for fixed $n\ge2$, whereas $D_R>e^{-10M^{2/3}}$. This proves the claim.
\end{proof}

The conclusion is stable under requiring the perturbation to be as small as
desired in any prescribed $C^\infty$ neighborhood, by increasing $M_0$.
For fixed $n$ the proof also gives $\log(D_R/\dr)\sim 2R$.

\begin{cor}\label{cor:interior}
Given a finite $N\ge2$, one may instead choose $f$ as in
Theorem~\ref{thm:near} with divergence required only for $2\le n\le N$,
and with $f=F$ on neighborhoods of both endpoints.
\end{cor}
\begin{proof}
Choose $0<\alpha<\min\{1/10,1/(2N\log 3)\}$, so that
$4\alpha\log3<d<2/N$ is possible. Fix such a $d$.
Choose the coprime $J_M$ in $[\alpha M,4\alpha M]$ by the same two-prime
argument. Keep the widths and heights of the bumps unchanged. Their
supports now lie in $\alpha/2\le t\le5\alpha$, where both $-F'$ and $F''$
have positive lower bounds. The total excluded length for a target
difference $e^{-dM}$ is at most
$2M3^{4\alpha M}\exp(M^{2/3}-dM)=o(1)$. The terminal spread is unchanged
for large $R$ and $2/n>d$, which proves divergence.
\end{proof}
Neither construction decides whether the exact function $F$ itself
satisfies \eqref{eq:law}.

\section{What the exceptional transitions control}\label{sec:product}
Assume for this section that values are strictly decreasing. Following
\cite[v1, Sections 3--5]{A}, write $C_n=n/(n-1)$ and let $r_1$ be the first
$r\in\{1,\ldots,R-1\}$ with $D_r<\delta_r+\gamma_r$, when it exists.
A transition with a successor, $0\le r\le R-2$, is called bad if
\begin{equation}\label{eq:bad}
        C_n|\delta_r-\delta_{r+1}|>\gamma_r .
\end{equation}
This is failure of (S1) in \cite{A}. Unless specified otherwise, let
$\mathcal B$ consist of bad transitions with $r\ge r_1$, set $b=|\mathcal B|$
and put $\Pi=\prod_{r\in\mathcal B}\delta_r/\delta_{r+1}$. The estimates
using $r_1$ below assume that it exists.

\subsection{A finite counterexample}
The bound $D_R\le C_n\Pi\dr$ was proposed in \cite[v1, Proposition E]{A}
and \cite[v9, Proposition 7]{B}. Arslan's correction \cite[v3]{A} and
\cite[v13, Sections 7 and 11]{B} replace the earlier conditions by a different
gap criterion. We isolate the failure of the old product estimate, counting
only transitions with a successor, and prove an additive bound under the
original entry hypothesis. The 27 December addendum to \cite{M}
identifies a related difficulty for two players by counting drops by a
factor greater than two. This test agrees with \eqref{eq:bad} on convex
two-player grids. In that example the spreads start at $100,1$ and
continue to decrease by a factor of $1.9$. They sum to less than $3$
after the first round, so $r_1$ never exists. Here the large drop
occurs strictly \emph{after} entry.

For $n=2$ take the decreasing convex grid
\[
       (110,94,\ 78,62,\ 46,30,\ 14,10,\ 6,4,\ 2,1).
\]
Its successive differences are positive and nonincreasing. Since
$D_{r+1}=|D_r-\delta_r|$, the entire calculation is
\begin{center}
\begin{tabular}{lrrrrrrr}
\toprule
$r$&0&1&2&3&4&5&6\\
\midrule
$\delta_r=\gamma_r$&16&16&16&4&2&1&\textemdash\\
$D_r$&0&16&0&16&12&10&9\\
\bottomrule
\end{tabular}
\end{center}
Thus $r_1=1$, $\mathcal B=\{2\}$, $\Pi=4$, and $D_6=9>8=C_2\Pi\dr$.

\begin{prop}\label{prop:family}
For every $n\ge2$ there are positive strictly decreasing convex grids with
$r_1=1$, $b=1$ and $\Pi=2n$ on which $D_R/\dr$ is arbitrarily large.
\end{prop}
\begin{proof}
Take $q=(n-1)/n$, $a>0$, $H=2na$ and prescribe the $3+m$ spreads
\[
                  H,\ H,\ H,\ a,\ aq,\ \ldots,\ aq^{m-1}.
\]
Use equal spacing $\delta_r/(n-1)$ inside each round, and take the gap
between rounds equal to the spacing in the later round. Starting at the
last value $1$ and working backwards gives the required convex grid.
The first two rounds equalize all totals and $D_3=H$. Also $D_1=H$ gives
$r_1=1$. For each transition wholly in the geometric tail,
$C_n(1-q)\delta_r=\gamma_r$, so the only bad transition is $r=2$.
Track two players realizing the range after round three. Each later round
can reduce their directed difference by at most its spread. Thus
$D_R\ge H-\sum_{\ell=0}^{m-1}aq^\ell>H/2$, while $\dr=aq^{m-1}\to0$.
\end{proof}

\subsection{An additive replacement}
A good transition preserves the bound $D_r\le C_n\delta_r$ because
$\delta_r+\gamma_r\le C_n\delta_r$ and
$C_n(\delta_r-\delta_{r+1})\le\gamma_r$. After an earlier bad transition,
preserving a larger factor $C_nP$ by the same argument would require
$C_nP(\delta_r-\delta_{r+1})\le\gamma_r$ when the spread decreases.
Condition (S1) controls only the expression with $P=1$.

\begin{prop}\label{prop:repair}
With $z_+=\max(z,0)$ one has
\[
 D_R\le C_n\dr-\gamma_{R-1}
        +\sum_{r=r_1}^{R-2}
        \big(C_n(\delta_r-\delta_{r+1})-\gamma_r\big)_+ .
\]
Only bad transitions with decreasing spread can contribute to the sum.
\end{prop}
\begin{proof}
Put $X_r=(D_r-C_n\delta_r)_+$ for $r_1\le r<R$. Then $X_{r_1}=0$.
By \eqref{eq:pair} and $\delta_r+\gamma_r\le C_n\delta_r$,
\[
                  D_{r+1}\le C_n\delta_r-\gamma_r+X_r .
\]
Subtracting $C_n\delta_{r+1}$ and taking positive parts increases $X_r$
by at most the indicated summand. Apply the displayed inequality once more
in the final round.
\end{proof}

\subsection{Uniform control for a fixed profile}
Proposition~\ref{prop:family} varies the grid with the number of rounds.
There is a different conclusion when one samples a single profile.

\begin{cor}\label{cor:rescue}
For a fixed continuous strictly decreasing convex profile, suppose the
product over \emph{all} bad transitions is bounded uniformly in $R$ for
one fixed $n\ge2$. Then \eqref{eq:law} holds for every fixed $n\ge2$.
If $f$ has a finite negative right derivative at $0$, it suffices to
bound the product starting at $r_1$ for all large $R$.
\end{cor}
\begin{proof}
All ratios in the product are at least one by convexity. If the penultimate
transition is bad, the whole product dominates its ratio. If good, then
$\delta_{R-2}-\dr\le\gamma_{R-2}/C_n\le\delta_{R-2}/n$, so the ratio is
at most $C_n$. Apply Theorem~\ref{thm:double}. For the last assertion,
writing $s=-f'_+(0)>0$, one has $M D_1=M\delta_0\to(n-1)s$,
$M\delta_1\to(n-1)s$ and $M\gamma_0,M\gamma_1\to s$. This follows
by expanding $f(k/M)=f(0)-sk/M+o(M^{-1})$ for $0\le k<2n$. Hence $r_1=1$ eventually and
the transition at zero is good eventually.
\end{proof}

\section{Separating the count and the product}\label{sec:arith}
The addendum to \cite{M} asks whether the two finiteness conditions
can be separated and suggests choosing successive grids much farther
apart. Our rational breakpoints keep the count bounded on all grids
while the product diverges along a subsequence. An integer obstruction
detects the discrepancy on selected grids, and a derivative estimate
controls the number of bad transitions on \emph{every} grid.
\subsection{An arithmetic obstruction}
\begin{thm}\label{thm:lattice}
Set $B_1=36$, $a_1=1$, and for $j\ge1$ put
\[
 B_{j+1}=(j+1)B_j^{j+13},\qquad a_{j+1}=a_j B_j^{-j-10},\qquad
 t_j=B_j^{-1}.
\]
With $z_+=\max(z,0)$, define one fixed function
\begin{equation}\label{eq:layers}
 f(x)=1+\sum_{i\ge1}a_i(1-x-t_i)_+^4.
\end{equation}
This positive strictly decreasing and strictly convex $C^3$ function has
$f'(1)=0$. For every fixed $n\ge2$, set $c=n^2+2$. For all sufficiently large
$j$, the length $M=c B_j$ is divisible by $n$ and the minimum over
all allocations with $R=M/n$ items per player satisfies
\[
          \frac{\opt}{\dr}\ge \frac{B_j^{j+6}}{2c^4}-M
          \longrightarrow\infty .
\]
\end{thm}
\begin{proof}
Uniform convergence through three derivatives follows from $\sum a_i<\infty$
and bounded derivatives of the truncated fourth powers. At every $x<1$ some
summand has strictly negative first derivative and strictly positive second
derivative. Since $B_i\mid B_{i+1}$ and $j!\mid B_j$, eventually $n^2\mid B_j$
and $n\mid B_{j-1}$.

Work on one such grid. Remove the identical ones and use the unit
$h=a_j/M^4$. At each pick $k$ the first $j$ layers contribute, in these units,
\[
            \sum_{i\le j}\frac{a_i}{a_j}\left(M-M/B_i-k\right)_+^4.
\]
All entries are integers. Every earlier layer is a multiple of $n$, since
$a_{j-1}/a_j=B_{j-1}^{j+9}$. Put $m=M-c$. The total of layer $j$ is
$\sum_{\ell=0}^{m}\ell^4$. We have $m+2=cB_j-n^2$, a multiple of
$n^2$. In the sum through $m+1$ each residue class modulo $n$ occurs
$(m+2)/n$ times, itself a multiple of $n$. Removing $(m+1)^4$
leaves residue $-1$ modulo $n$. This works for composite $n$ as well.

Consequently two integer player totals differ by at least one. The discarded
tail contributes to each item a value in $[0,E]$ with $E=2a_{j+1}$, by the
geometric bound on the coefficients. Thus $\opt\ge h-ME$. Every one of the
first $j$ layers vanishes on the last $n$ picks because $c>n$, so
$0<\dr\le E$. As $h/E=B_j^{j+6}/(2c^4)>M$ for large $j$,
the numerator bound is positive. Thus $\opt/\dr\ge(h-ME)/E$.
\end{proof}

\key{A small certificate.} For $n=3$ and $j=1$ the same proof applies without
earlier layers. Here $M=396$, $m=385$ and the integer residue is $2$ modulo $3$.
The full infinite profile gives $\opt/\dr\ge 2{,}675{,}792$. This lower bound
applies even if the allocation may use future values.

\subsection{Counting transitions on arbitrary grids}\label{sec:separate}
\begin{thm}\label{thm:separate}
For \eqref{eq:layers} and every fixed $n$, the count $b$ stays bounded over all grids where $r_1$ exists, while $\Pi$ and
$D_R/\dr$ both tend to infinity along $M=(n^2+2)B_j$. This remains true if
one counts all transitions, including those before entry.
\end{thm}
\begin{proof}
Use distance $t$ from the endpoint and put
$V(t)=-f'(1-t)=\sum_i V_i(t)$, $V_i(t)=4a_i(t-t_i)_+^3$.
For two successive rounds let $t=1-(nr+2n-1)/M$ and $s=t+(2n-1)/M$.
Their sampling intervals lie in $[t,s]$ in this coordinate. Since $V$ increases,
\[
 \gamma_r\ge V(t)/M,\qquad
 0\le\delta_r-\delta_{r+1}\le (n-1)(V(s)-V(t))/M.
\]
Thus $V(s)-V(t)\le V(t)/n$ suffices. Put $\eps=1/(2n)$ and choose $K>2n$
so large that $(1+2n/K)^3-1\le\eps$. If $t-t_i\ge K/M$, then
$V_i(s)-V_i(t)\le\eps V_i(t)$. If $t_i\ge s$ the difference vanishes.
All other indices have $|t-t_i|\le K/M$.

Let $J$ be the largest index with $B_J\le M$, taking $M$ large. Exclude
$t\le(K+1)/M$ and $|t-t_J|\le K/M$. These exclude only $O_n(1)$ transitions
as $t$ is spaced by $n/M$. For $i>J$ we have $t_i<1/M$, hence $t-t_i\ge K/M$.
Index $J$ also obeys one of the two simple bounds above.
For any remaining nearby $i<J$, we have $M\ge B_{i+1}$, so, uniformly for
large $M$, $t\ge 3t_i/4$ and $t_{i+1}\le t_i/2$. Hence
\[
 \frac{V_i(s)-V_i(t)}{V_{i+1}(t)}
  \le [4(K+2n)]^3\,\frac{a_i}{a_{i+1}}\left(\frac{B_i}{M}\right)^3
  \le\eps .
\]
To see uniformity, for $M\ge B_{i+1}$ the variable factor is at most
$(i+1)^{-3}B_i^{-2i-26}$, while $KB_i/M\le K/((i+1)B_i^{i+12})$.
Both bounds tend to zero with $i$. Fix an index cutoff making the
first estimate, including $[4(K+2n)]^3$, at most $\eps$ and the second at
most $1/4$ above the cutoff. For the finitely many smaller indices the
original quantities tend to zero with $M$. The second estimate gives
$t\ge t_i-K/M\ge3t_i/4$ as used above.
The nearby terms charge distinct indices $i+1$, so their sum is bounded
by $\eps V(t)$. All other terms cost at most another $\eps V(t)$.
This proves boundedness of $b$ uniformly over all large $M$.
The finitely many smaller grids do not affect the assertion.

On the special grids consider the round containing the sample at distance
$(c+1)/M$ from $1$. The scaled layer takes value $1$ there and either $0$ or $16$ at a
neighboring pick in that round. Its spread is therefore at least $h$,
and a next round exists since $c+1>n$. Every pick in it lies at distance
at most $c/M=t_j$ from $1$, so layers $1,\ldots,j$ vanish there. Its
spread is at most $E$ in the notation of Theorem~\ref{thm:lattice}. Thus their ratio diverges, forcing a bad transition
since $\gamma_r\le\delta_r/(n-1)$. All other factors are at least one by
convexity. Finally $D_1=\delta_0<\delta_1+\gamma_1$ for large $M$ by
$f'(0)<0$ and continuity of $f'$, so $r_1=1$. The transition just exhibited occurs at
$r=R-\lceil(c+1)/n\rceil$, hence after entry for all large $j$.
\end{proof}

\subsection{Unbounded count and product with bounded discrepancy}
The following converse example shows that even simultaneous growth of both
statistics need not force large relative errors.

\begin{prop}\label{prop:converse}
There is a fixed positive strictly decreasing strictly convex $C^2$ profile
for which \eqref{eq:law} holds for every fixed $n$, while $b$ and $\Pi$
both tend to infinity along $R=2^m$.
\end{prop}
\begin{proof}
Let $S$ be a nondecreasing $C^1$ function, zero on $(-\infty,0]$ and one
on $[1,\infty)$. Put $t_i=2^{-i}$ for $i\ge1$ and define
\[
 V(t)=t^4+4\sum_{i\ge1} t_i^4 S\left(\frac{t-t_i}{t_i^2}\right),
 \qquad f(x)=1+\int_0^{1-x}V(t)\dd t .
\]
The derivative series converges uniformly since its terms are $O(t_i^2)$.
The function $V$ is strictly increasing and $V(t)\asymp t^4$ by geometric
summation over $t_i<t$. Thus Theorem~\ref{thm:power} applies with $p=5$.
The right derivative of $f$ at zero is negative, so $r_1=1$ eventually.

Set $R=2^m$, $h=1/(nR)$ and take
$\lceil(m+\log_2 n)/2\rceil\le i\le m-1$. Then $t_i$ is a multiple of $1/R$
and $t_i^2\le h$. The interval of the round immediately before this boundary
in play lies in $t\ge t_i+h$, where $V(t)\ge5t_i^4$. The next round lies
in $t\le t_i$, where
$V(t)\le t_i^4+4\sum_{k>i}t_k^4=(1+4/15)t_i^4$. These intervals have equal
length. Hence their spread ratio is at least $75/19>2\ge C_n$, forcing
\eqref{eq:bad}. The indices give distinct transitions after entry, their
number tends to infinity, and every other factor is at least one.
\end{proof}

\section{Further questions}
The exact criterion in Theorem~\ref{thm:double} leaves a natural question.
Can the actual behind-first range obey \eqref{eq:law} on all sufficiently
fine grids of a strictly decreasing convex profile for which doubling fails?
A positive example would have to exploit cancellations not captured by
\eqref{eq:pair}. For two players this is a question about iterated absolute
differences. In particular, the unperturbed $1+\exp(-2/(1-x))$ remains of
interest. For pure powers, does an analogue of the exact factor in
Theorem~\ref{thm:optimal} exist for three or more players? The reduction to
one scalar absolute difference no longer applies.

\section*{Verification and availability}
\begingroup\linespread{1.02}\small
The proofs are given in the text. The accompanying source files use Lean
4.35.0 and its standard library. They establish the ordered pair estimate,
a sufficient condition for $D_R\le U$, the finite criterion used in
Theorem~\ref{thm:one}, the additive estimate of
Proposition~\ref{prop:repair} given the one-round inequalities, the full
six-round computation, and the congruence and perturbation lemmas used
in Theorem~\ref{thm:lattice}. For the two-player recurrence they prove
Theorem~\ref{thm:period} and the equivalence between an eventual integer
bound $K$ in scaled units and the conditions $S_j\le K$ for all $j$.
The exported terms were rechecked with \texttt{con-ron -{}-verified}.
The analytic arguments, including the location and asymptotic size of
the maximum, and the probabilistic and category arguments have not been
formalized.

The supplementary Python scripts use exact integer and rational arithmetic.
For example, \texttt{check.py} checks \eqref{eq:suffix} on all 26,429 weakly
decreasing grids with $2\le n\le5$, $1\le R\le4$ and entries in
$\{1,\ldots,5\}$. Equality $D_R=U$ occurs in 16,604 cases. \texttt{verify.py} checks two full periods through $p=10$ by direct
allocation, and tests the additive estimate at 64,432 valid starting states
on the same 26,429 grids. The supplement includes replay instructions
and outputs.\ifdefined\Anonymous\else\ The \href{https://mingon-kim.nut40000000.chatgpt.site/papers/behind-first.zip}{verification files and source}
are available on the author's website.\fi\par\endgroup

\ifdefined\Anonymous\else
\subsection*{Availability and licensing}
The public preprint is distributed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International license}.
\par
\ifx\FundingText\empty\else\smallskip\noindent\textbf{Funding.} \FundingText\par\fi
\ifx\InterestText\empty\else\smallskip\noindent\textbf{Competing interests.} \InterestText\par\fi
\fi

\newpage
\begingroup\linespread{1.035}
\endgroup
\subsection*{AI Disclosure}
The author set the research goal and verification criteria.
OpenAI Codex (GPT-6, 27--30 December 2026, UTC)
selected the specific questions, searched the literature, developed the
proofs and examples in Sections 2--8, wrote and ran the verification code,
and drafted and revised the entire manuscript, including Sections 1 and 9.
The author has personally checked and understood parts of the work and
takes responsibility for the manuscript.
\end{document}